\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\AAref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Aut}{\operatorname{Aut}}
\date{2 January 2027}
\title[Rational planes and a finite test]{Rational planes in silting fans and a finite test for brick-finiteness in rank three}
\hypersetup{pdftitle={Rational planes in silting fans and a finite test for brick-finiteness in rank three},pdfauthor={Santiago Pineda Montoya}}
\thanks{Preprint, version 1.0. \href{https://doi.org/10.5281/zenodo.25910237}{doi:10.5281/zenodo.25910237}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
For an $E$-finite algebra, each rational plane is covered by finitely many cones of the two-term silting fan. In rank three we describe the missing directions using torsion classes. For a split basic algebra over any field with three simples whose third radical power has zero off-diagonal corners, brick-finiteness is equivalent to membership in the fan for the integral vectors of $\ell^1$-norm at most five. The testing radius five and the upper bound nine on the norms of indecomposable two-term presilting classes are both optimal. We prove the criterion by reducing a differential to two successive matrix problems. The second permits a reduction from a triangle to a path. A commutation test on projective maps extends the criterion to a class of algebras of unbounded Loewy length. The general three-simple case of Demonet's conjecture remains open in this paper.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $A$ be a finite-dimensional algebra over a field $k$. We use left
modules, applying right-module statements to $A^{\mathrm{op}}$. Write
$\operatorname{mod}A$ for the finite-dimensional modules and
$\operatorname{proj}A$ for their full subcategory of projectives. A
\emph{brick} is a nonzero module with division endomorphism ring. A
\emph{semibrick} is a set of isomorphism classes of bricks with zero Hom
in both directions between distinct members. The algebra is
\emph{brick-finite} if it admits only finitely many isomorphism
classes of bricks in $\operatorname{mod}A$.

Let $J$ be the Jacobson radical of $A$, let $S_1,\ldots,S_n$ represent
the simple modules and let $P_i$ be the projective cover of $S_i$. We
call $n$ the rank of $A$. We call $A$ split if $\End_A(S_i)=k$ for all
$i$, and basic if the regular module is the sum of the $P_i$, once each.
We work in the homotopy category $K^b(\operatorname{proj}A)$ with
cohomological shift. For two-term complexes $X,Y$, concentrated in
degrees $-1,0$, set
\[
 e(X,Y)=\dim_k\Hom_{K^b(\operatorname{proj}A)}(X,Y[1]),\qquad
 d(X,Y)=\max\{e(X,Y),e(Y,X)\}.
\]
A two-term complex is \emph{presilting} if $e(X,X)=0$, and
\emph{silting} if in addition it generates the homotopy category as
a triangulated category closed under direct summands. A basic complex
is a direct sum of pairwise nonisomorphic indecomposables.

Write $K=K_0(\operatorname{proj}A)=\bigoplus_i\mathbb Z[P_i]$
for the split Grothendieck group and
$K_{\mathbb R}=K\otimes_{\mathbb Z}\mathbb R$. The class, or
$g$-vector, of $X$ is $[X]=[X^0]-[X^{-1}]$ in $K$, with
$\ell^1$-norm computed in the displayed basis. The two-term silting
fan consists of the nonnegative spans of the classes of the
indecomposable summands of basic two-term silting complexes and
all faces of these cones. We write $\Sigma$ for its support.
The algebra is $E$-finite if $K\subseteq\Sigma$.

Demonet's lattice point question \cite[Question~3.49]{Dem}, in the
form of \cite[Conjecture~1.1]{EnE}, asks whether every $E$-finite
algebra is brick-finite. By the silting and brick criteria
\cite{AIR,DIJ,EnE}, this asks whether covering the integral lattice
forces the fan to be finite. We use two standard facts throughout
\cite[Section~2]{EnE}. Every presilting complex admits a silting
completion, and each integral point of $\Sigma$ has a unique
two-term presilting representative up to isomorphism, with
multiplicities allowed.

Enomoto proved the implication in rank at most two
\cite[Theorem~8.4]{EnE}. We compare two different extension triangles
with the \emph{same} presilting representative of their common class.
This removes the directionality hypothesis in the planar sector
argument of \cite[Remark~8.5]{EnE} and proves
Theorem~\ref{thm:allplanes}. In rank three every direction outside the
fan would have rationally independent coordinates.
Theorem~\ref{thm:missingcuts} describes how such directions would
encode torsion classes.

For our second result suppose $A$ basic and choose a complete system
of orthogonal primitive idempotents $e_i$ with $P_i=Ae_i$.
\begin{theorem}\label{thm:test7}
Let $A$ be split basic with three simples over a field $k$, so each simple has endomorphism ring $k$. Assume $e_j J^3 e_i=0$ for $i\ne j$. The following are equivalent.
\begin{enumerate}
\item There are finitely many isomorphism classes of bricks.
\item The algebra is $E$-finite.
\item Every integral vector of $\ell^1$-norm at most five is in the support of the two-term silting fan.
\end{enumerate}
Under these conditions every indecomposable two-term presilting complex has class of $\ell^1$-norm at most nine. Both five in (3) and nine in the last bound are optimal, even for $J^3=0$.
\end{theorem}
The test uses ranks of symbolic linear maps, or equivalently nonvanishing of minors over a rational function field. Corollary~\ref{cor:geometric} justifies this also over finite fields. The new implication to check is (3) to (1). Section~\ref{sec:test} proves it independently of the sector argument. In particular the test applies when $J^3=0$, without a tameness hypothesis. See Corollary~\ref{cor:cuttest} for a further sufficient condition.

For radical-square-zero algebras, Adachi's criterion uses separated
quivers \cite{Ad} and Aoki's sign decomposition gives hereditary
problems in individual orthants \cite{Aoki}. For radical cube zero
see Adachi and Aoki on the symmetric case \cite{AA} and Wang on
two-point monomial algebras \cite{Wang}. In rank three the first
layer of a differential in a fixed orthant reduces to a path with
at most three vertices once the smallest tests hold. We retain the
second layer and work out its residual matrix problem. A triangle
in that problem admits an elementary operation leading to a path
with four vertices. This yields a uniform test and the two sharp
bounds. The arguments in Section~\ref{sec:test} also apply when
$J^3$ has nonzero diagonal corners.

\subsection*{Maps on projective terms}
Write $\rad(P,Q)$ for the maps $P\to Q$ with image in $JQ$ and
$\rad^m(P,Q)$ for the maps with image in $J^mQ$. These are the
powers of the categorical radical, as one sees by decomposing the
projectives and multiplying their corner matrices. A complex is
minimal when its differential is radical. Every two-term complex
is a direct sum of a minimal one and contractible identity blocks,
by elementary row and column operations. A homotopy equivalence
between minimal complexes is a chain isomorphism since the
compositions with its homotopy inverse induce identities on the
tops $P/JP$ of the terms. Thus a decomposition of a minimal
complex in the homotopy category can be realized on the terms.

For $X=(P^-\xrightarrow{D}P^+)$ and $Y=(Q^-\xrightarrow{E}Q^+)$,
chain maps to $Y[1]$ modulo homotopy give
\[
 \Hom_{K^b(\operatorname{proj}A)}(X,Y[1])\cong
 \frac{\Hom_A(P^-,Q^+)}
 {\Hom_A(P^+,Q^+)D+E\Hom_A(P^-,Q^-)} .
\]
In particular $X$ is presilting exactly when
$\partial_D:(p,q)\mapsto pD-Dq$ from
$\End_A(P^+)\oplus\End_A(P^-)$ to $\Hom_A(P^-,P^+)$ is
surjective. We call this the rank test. If $X$ is minimal and presilting,
the two projective terms have disjoint supports in the projective
basis, since a common indecomposable would supply a nonradical
block outside the image. This description is also used for
projective presentations in \cite{DF}.

\section{Rational planes in the two-term silting fan}\label{sec:demfan}
By a rational plane we mean a two-dimensional real linear subspace
spanned by lattice vectors. Unless the terms of a complex are
explicitly under discussion, morphisms of complexes are taken
in the homotopy category.

\begin{lemma}\label{lem:bothmediants}
Let $X,Y,Z$ be presilting with $[Z]=[X]+[Y]$. Then
\[
 \max\{e(Z,X),e(Y,Z)\}\leq \max\{0,e(Y,X)-1\}.
\]
Consequently
\[
 \max\{d(X,Z),d(Z,Y)\}\leq \max\{0,d(X,Y)-1\}.
\]
\end{lemma}

\begin{proof}
We use the extension argument of \cite[Lemma~8.1]{EnE} twice.
For the first inequality choose $w:Y\longrightarrow X[1]$ nonzero
if possible and zero otherwise. In the triangle
\[
 X\longrightarrow Z_w\longrightarrow Y\xrightarrow{w}X[1],
\]
the middle term can be represented on the projective terms of
$X\oplus Y$ by a block triangular differential. Applying
$\operatorname{Hom}(-,X[1])$ and $\operatorname{Hom}(Y,-)$ gives
the exact rows
\[
\begin{aligned}
 \operatorname{End}(X)&\longrightarrow\operatorname{Hom}(Y,X[1])
       \longrightarrow\operatorname{Hom}(Z_w,X[1])\longrightarrow 0,\\
 \operatorname{End}(Y)&\longrightarrow\operatorname{Hom}(Y,X[1])
       \longrightarrow\operatorname{Hom}(Y,Z_w[1])\longrightarrow 0 .
\end{aligned}
\]
The terminal zeros use $e(X,X)=e(Y,Y)=0$. Each first map
sends the identity to $w$ up to sign. This proves the first bound
with $Z_w$ in place of $Z$. By \cite[Lemmas~2.9 and~2.10]{EnE},
$Z$ has a representative on the same terms, and replacing the
differential by this presilting one cannot increase either dimension.
The proof has used no condition on $e(X,Y)$. Interchanging $X$ and
$Y$ therefore bounds $e(Z,Y)$ and $e(X,Z)$ as well. The two comparison
triangles may be different, but both comparisons apply to $Z$.
\end{proof}

\begin{theorem}\label{thm:allplanes}
Suppose $A$ is $E$-finite. For linearly independent $u,v\in K$ with
presilting representatives $X,Y$, the sector
$\mathbb R_{\geq 0}u+\mathbb R_{\geq 0}v$ can be subdivided into at
most $2^{d(X,Y)}$ sectors, each contained in one silting cone.
In particular every rational plane through zero in $K_{\mathbb R}$
is covered by finitely many silting cones.
\end{theorem}

\begin{proof}
For $d(X,Y)=0$ complete $X\oplus Y$ to a silting complex.
Otherwise insert the ray $u+v$. Its presilting representative exists
by $E$-finiteness. Lemma~\ref{lem:bothmediants} decreases the integer
bound on each of the two resulting sectors, giving the assertion by
induction as in \cite[Lemma~8.2]{EnE}. Given an integral basis $u,v$
of the lattice in a rational plane, use the four choices of signs.
\end{proof}

The point of the two comparisons is to remove the one-sided vanishing
hypothesis in \cite[Remark~8.5]{EnE}. In particular a weight whose
coordinates in an integral basis span a space of dimension at most
two over $\mathbb Q$ lies in $\Sigma$. Indeed it is a real linear
combination of at most two rational vectors.

\section{A subdivision with three generators}

For an $E$-finite algebra let $d(u,v)$ mean $d(X,Y)$ for the
presilting representatives of $u,v\in K$. Call the vectors compatible
if this number is zero. A finite set of pairwise compatible vectors
lies in a single silting cone, by taking the direct sum and completing.
We use
\[
 d(u+v,w)\leq d(u,w)+d(v,w).
\]
Indeed compare the presilting differential of class $u+v$ with the
split differential on the same terms in both arguments of $e$, as
in \cite[Lemmas~2.9, 2.10 and Remark~8.5]{EnE}.

\begin{theorem}\label{thm:unittriangle}
Suppose $A$ is $E$-finite. Let $a,b,c\in K$ be linearly independent
and assume that $d$ is at most one on each pair. Their positive hull
is a union of at most $42$ simplicial cones, each contained in a
silting cone.
\end{theorem}

\begin{proof}
Put $v=b+c$, $w=a+c$ and $t=a+b+c$. By
Lemma~\ref{lem:bothmediants} each pair sum is compatible with both
its summands. Moreover $d(a,v)\leq 2$, so the same lemma yields
$d(a,t),d(v,t)\leq 1$, and likewise for the cyclic choices.

First suppose $a,b$ are compatible. Then $d(a,v),d(b,w)\leq1$,
so $t$ is compatible with $a,b,v,w$. Subdivide the triangle,
writing $xyz$ for the cone on $x,y,z$, into
\[
 abt,\quad awt,\quad bvt,\quad cwt,\quad cvt.
\]
These subdivisions can be read in the affine section in which the
sum of the three original coordinates is one. The first three cones
have compatible generators. Split the last two along $c+t$.
This vector is compatible with $c,t$ by $d(c,t)\leq 1$, and with
$w,v$ by subadditivity. Thus seven cones suffice in this case.

In general use the six triangles from the center $t$ to the three
vertices and the three edge midpoints. Each has one compatible pair
(a vertex and an incident midpoint), and its other two values of $d$
are at most one by the first paragraph. The special case applies to
each triangle separately. This gives a cover by $6\cdot7$ cones.
\end{proof}

One can also cover a triangle with
$d(a,b)\leq2$, $d(a,c)\leq1$ and $d(b,c)=0$. Indeed split along
$a+b$. Its distances to $a,b$ are at most one by
Lemma~\ref{lem:bothmediants}, and its distance to $c$ is at most
one by subadditivity. Theorem~\ref{thm:unittriangle} applies to
both pieces.

\subsection{Lifting through a socle ideal}

Let $J$ be the radical of $A$, let $I\subseteq J$ be a two-sided
ideal with $JI=IJ=0$, and put $\bar A=A/I$. Reduction $P\mapsto P/IP$ identifies
the two projective lattices, as $I$ is contained in $J$. Projective maps over $A/I$ lift by projectivity. A minimal two-term complex is said
here to have scalar action on the tops if every chain endomorphism
induces the same scalar on the tops of both projective terms.
This condition concerns the action on the terms, and allows
nonzero endomorphisms inducing zero there.

\begin{lemma}\label{lem:soclelift}
Suppose $A$ is $E$-finite and $X,Y$ are minimal presilting
complexes whose reductions $\bar X,\bar Y$ have presilting direct sum and
have scalar action on the tops individually. Then
\[
 e(X,Y)+e(Y,X)\leq 1 .
\]
\end{lemma}

\begin{proof}
Write $D:P^{-1}\to P^0$ for the block diagonal differential of
$X\oplus Y$, and set
\[
 \mathcal D=\operatorname{Hom}_A(P^{-1},P^0),\qquad
 \partial_D(p,q)=pD-Dq
\]
for endomorphisms $p,q$ of $P^0,P^{-1}$, respectively. The
cokernel of $\partial_D$ is the degree-one Hom space from
$X\oplus Y$ to itself in the homotopy category. Its diagonal
blocks vanish. Since $\partial_{\bar D}$ is surjective and maps of
projective terms lift, choose a vector space complement
$L\subseteq\mathcal D$ to $\operatorname{im}\partial_D$ made of
off-diagonal maps with image in $IP^0$ (using left modules).
In particular $\dim L=e(X,Y)+e(Y,X)$.

We may extend scalars to an algebraic closure for the following
rank computation. Surjectivity, complements and the scalar-action
condition persist. For the last statement take kernels of the chain map equations and extend the original linear restrictions on the tops. Here after extension one may work modulo the extended ideal $J\otimes_k\overline{k}$ throughout, even if the radical of the extended algebra is larger. The locus of presilting differentials in
$\mathcal D$ is open by the rank test and nonempty by $E$-finiteness
and \cite[Lemma~2.9]{EnE}. The map
\[
 \operatorname{Aut}(P^0)\times\operatorname{Aut}(P^{-1})\times L
 \longrightarrow\mathcal D,\qquad
 (g,h,Z)\longmapsto g(D+Z)h^{-1}
\]
is dominant. Indeed its differential at $(1,1,0)$ has image
$\operatorname{im}\partial_D+L=\mathcal D$, and both source and
target are smooth. Consequently $D+Z$ is presilting for some $Z\in L$.

For any $W\in L$ write $W=\partial_{D+Z}(p,q)$.
Reduction shows that $(\bar p,\bar q)$ is a chain endomorphism of
$\bar X\oplus\bar Y$. Its two diagonal pairs act by scalars
$\lambda_X,\lambda_Y$ on the respective tops. Modulo
$\operatorname{im}\partial_D$ only $pZ-Zq$ matters, and only its
off-diagonal blocks survive. These involve just the diagonal blocks
of $p,q$ since $Z$ is off-diagonal. Multiplication by any map zero
on tops on either side of $Z$ vanishes by $JI=IJ=0$.
Thus all classes of $W$ are multiples of the class of the fixed
matrix with off-diagonal blocks $Z_{12},-Z_{21}$, with multiplier
$\lambda_X-\lambda_Y$. This proves the bound.
\end{proof}

\begin{corollary}\label{cor:soclelift}
Let $A$ be $E$-finite of rank three. If $A/I$ is brick-finite and
every indecomposable minimal two-term presilting complex over $A/I$
has scalar action on the tops, then $A$ is brick-finite.
Over an algebraically closed field the scalar-action hypothesis
holds, in particular, if each such complex uses each indecomposable
projective at most once in its two terms together.
\end{corollary}

\begin{proof}
Reduction preserves presilting by the surjectivity test above and
lifting maps of projectives. For each generator of a maximal silting
cone of $\bar A$, take its minimal presilting representative over
$A$ by $E$-finiteness. Its reduction is minimal and is the required
indecomposable complex by uniqueness of the presilting representative
of a class. Lemma~\ref{lem:soclelift} gives the pairwise bounds of
Theorem~\ref{thm:unittriangle}. The finitely many maximal cones
of $\bar A$ cover the space, so finitely many silting cones of $A$
cover it too. This implies brick-finiteness as in
\cite[proof of Theorem~8.4]{EnE}.
For the last assertion the endomorphism algebra of an indecomposable
minimal complex is local. Each simple top occurring once gives a
character of this algebra to $k$, and all such characters coincide. Indeed each character kills the radical of this local finite-dimensional endomorphism algebra, and its division quotient then admits a $k$-algebra embedding in $k$. Here we may use chain endomorphisms, since passing to the homotopy category kills an ideal consisting of maps radical on both terms, hence a nilpotent ideal for a minimal complex.
\end{proof}

\begin{theorem}\label{thm:rankthreecube}
Every split $E$-finite algebra of rank three with $J^3=0$ is
brick-finite. Here split means that all simple endomorphism rings
are $k$, as holds in particular over an algebraically closed field.
\end{theorem}

\begin{proof}
We may assume $A$ basic. Put $I=J^2$. The quotient $\bar A=A/I$
is $E$-finite by reduction. Over $\bar A$ the two terms of a
minimal presilting complex have no common projective summand,
since a common identity block would survive in the cokernel of
the differential test. Fix the disjoint sets of projective types
used in degrees $-1$ and $0$. A differential is a collection of
matrices, with one matrix from the multiplicity space of $P_i$ in
degree $-1$ to that of $P_j$ in degree $0$ for each basis vector
of $\operatorname{Hom}_{\bar A}(P_i,P_j)$. Since the radical squares
to zero, changes of bases act through the general linear groups
on these multiplicity spaces.

Each such Hom space has dimension at most one. Otherwise on
$P_i\to P_j$ the image of the differential test would have dimension
at most one and could never be surjective, contradicting
$E$-finiteness for $[P_j]-[P_i]$. Thus the matrix problem has at
most three vertices and is an oriented subgraph of the three-vertex
path. In the only case with two edges, two maps have a common target
or a common source. For a common target split off the two kernels,
choose a basis adapted to the intersection of the two images, their
respective complements and a complement to their sum, then lift the
bases of the images to the sources. For a common source dualize.
This gives a direct sum of a finite list of complexes, each using
each projective at most once. For zero or one edge the assertion is
immediate by rank reduction. Hence $\bar A$ has finitely many
indecomposable presilting complexes and is brick-finite by the
two-term silting correspondence and the brick-finiteness criterion
recalled in \cite[Sections~1 and~2]{EnE}.
The character argument of Corollary~\ref{cor:soclelift} applies
over any split algebra, so this corollary gives the result.
\end{proof}

\begin{example}\label{ex:fourlayers}
The same numerical bound on pairs need not persist at the next
radical layer, even for an $E$-finite algebra. Over an algebraically
closed field specify the category of indecomposable projectives
by generators
\[
 P_3\xrightarrow{b}P_2\xrightarrow{a}P_1,\qquad
 t:P_1\to P_1,\qquad l:P_2\to P_2,
\]
with relations $t^2=l^2=tal=lb=0$, using composition from right
to left. This defines an algebra by taking the opposite endomorphism
algebra of the sum, for left modules. The radical cube is spanned by
$tab$ and the fourth power is zero. Consider
\[
 X=\left(P_2\oplus P_3\xrightarrow{\left(\begin{smallmatrix}
 a&0\\al&ab
 \end{smallmatrix}\right)}P_1^2\right),\qquad Y=P_3[1].
\]
Both are presilting. Indeed for the differential $D$ of $X$,
write $p=(u_{ij})+t(v_{ij})$ and
$q=\left(\begin{smallmatrix}d+el&cb\\0&f\end{smallmatrix}\right)$.
The coefficient columns of $pD-Dq$ at $a,ta,al$ in the first
column of the differential and at $ab,tab$ in the second are
\[
 \binom{u_{11}-d}{u_{21}},\quad v_{\bullet 1},\quad
 \binom{u_{12}-e}{u_{22}-d},\quad
 \binom{u_{12}-c}{u_{22}-f},\quad v_{\bullet 2}.
\]
These vary freely. For prescribed first and third columns
$(h_1,h_2)^{\mathsf t},(h_3,h_4)^{\mathsf t}$ take $d=e=0$,
$u_{11}=h_1$, $u_{21}=h_2$, $u_{12}=h_3$, $u_{22}=h_4$,
then choose $c,f$ for the fourth column and the columns $v_{\bullet j}$ of $(v_{ij})$ for the other two.
Also $e(X,Y)=0$, whereas $e(Y,X)=2$ because
the maps $P_3\to P_1^2$ factoring through the differential of $X$
are precisely the column vectors in $(k\cdot ab)^2$.
In the quotient by the radical cube the pair
is compatible. Both reductions are indecomposable. For $\bar X$
the displayed equations with the last vector omitted show that
the endomorphisms on the target top are the matrices
$\left(\begin{smallmatrix}d&e\\0&d\end{smallmatrix}\right)$
and on the source top are scalar $d$. The kernel of restriction
to the tops is nilpotent. This also exhibits the failure of the
scalar-action hypothesis.

We verify $E$-finiteness to distinguish this obstruction from the
absence of a presilting representative. For fixed disjoint projective
terms it suffices to find finitely many base-change orbits covering
a nonempty open subset of the space of differentials. One orbit
is then dense, and its stabilizer is smooth since it is open in
the vector space of pairs $(p,q)$ satisfying $pD=Dq$. The orbit
dimension formula gives surjectivity of $\partial_D$.
There are two cases involving the path $tab$.

For $P_2^u\oplus P_3^w\to P_1^v$ write the differential as
\[
 (aM+taB+alC,\ abD+tabE).
\]
Besides the ordinary changes of bases on $U=k^u$, $W=k^w$ and
$V=k^v$, we may make the following changes, with free matrices
of the appropriate sizes.
\[
 (B,E)\mapsto(B+HM,E+HD),\quad C\mapsto C+MS,\quad
 (D,E)\mapsto(D+MT,E+BT).
\]
Take $M$ of maximal rank. If $M$ is onto, choose $S,T$
with $MS=-C$, $MT=-D$, and then use $H$ to make $B$ vanish on a complement of $\ker M$. The two remaining maps
$B|_{\ker M},E$ have common target and independent changes of
bases on their domains. Any target change lifts to the chosen
complement of $\ker M$ by the isomorphism induced by $M$. They have only finitely many normal forms.

If $M$ is injective, write $V=U\oplus Q$ using $M$.
Kill $B$ and take $C,D$ with values in $Q$. They have finitely
many normal forms as maps to a common target. Take $D:W\to Q$
of maximal rank. This is a nonempty open condition since, before reduction, it asks that the matrix obtained by adjoining the columns of $D$ to $M$ have maximal rank. The first operation with $H|_U=0$ kills $E$
on a complement of $\ker D$. If $\ker D\ne0$, then $D$ is onto.
The remaining map $\ker D\to V$ has free domain changes of bases.
On $V$ we can use all upper block triangular matrices with diagonal
$(g,h)$ satisfying $hC=Cg$. Indeed $h$ lifts across $D$ and the
unwanted $U$-components of $C,D$ can again be removed without
changing $E$ since $B=0$. For a subspace $L\subseteq U\oplus Q$ let $R=L\cap U$
and $S'$ be its projection to $Q$. A section of $L\to S'$ has
the form $s\mapsto (\varphi(s),s)$. Extending $-\varphi$ to $Q$
gives precisely the upper block taking $L$ to $R\oplus S'$.
Apply this to the image of the remaining map.
There are finitely many orbits of these pairs under $(g,h)$.
Indeed split $U$ along $\ker C$ and $Q$ along $\operatorname{im}C$.
The unrestricted triangular blocks split $R,S'$ with respect to
these decompositions. The only coupled choice is a pair of
subspaces of $\operatorname{im}C$, up to a common basis change.
These are $C(R)$ and $S'\cap\operatorname{im}C$. Their dimensions
and the dimension of their intersection suffice, by choosing a
basis of their intersection and extending to bases of both.
The independent choices in $\ker C$ and $Q/\operatorname{im}C$
are classified by dimension.

For $P_3^w\to P_2^u\oplus P_1^v$ the two entries are
$bB,abD+tabE$. Adding multiples of the first row via $a,ta$ reduces
$D,E$ to maps on $\ker B$. The operation $E\mapsto E+HD$ leaves
only $E|_{\ker D}$ after fixing $D$ there. We have independent
changes of bases on $\ker D$ and arbitrary target basis changes
preserving $\operatorname{im}D$. Hence rank and the intersection
dimension with $\operatorname{im}D$ give finitely many possibilities.
All other sign choices use at most a single off-diagonal Hom space,
already included in the two cases by allowing zero multiplicities,
or have zero differential. This proves the assertion.
\end{example}

\section{Finiteness along a fixed wall}

Write $[M]\in K_0(\operatorname{mod}A)$ for the class of a module
$M$, with coordinates its composition multiplicities. A weight
$\theta$ is a vector in $K_{\mathbb R}$. To evaluate it on $M$ use
$[P](M)=\dim_k\operatorname{Hom}_A(P,M)$ and extend linearly.
A module is $\theta$-semistable if it has weight zero and all its
submodules have nonpositive weight. Stability requires a nonzero
module and strict inequalities on proper nonzero submodules.
Write $\mathcal W_\theta$ for the semistable subcategory.
We call a full subcategory wide if it is closed under extensions,
kernels and cokernels of its morphisms. In particular
$\mathcal W_\theta$ is wide, and its simple objects are the stable
modules \cite[Section~2]{EnE}.

\begin{proposition}\label{prop:planestable}
For an $E$-finite algebra of any rank, finitely many isomorphism
classes of bricks are stable at some weight in a fixed rational plane
through zero. More generally, fix a semibrick $\mathcal S$ of size
at least $n-2$. There are only finitely many bricks $B$ outside
$\mathcal S$ such that $\mathcal S\cup\{B\}$ is a semibrick.
\end{proposition}

\begin{proof}
On the relative interior of each face of a silting cone,
$\mathcal W_\theta$ is constant, equivalent to the module category
of a finite-dimensional algebra, and its simples are precisely
the stable modules \cite[Lemma~2.2 and Proposition~2.3]{EnE}.
Theorem~\ref{thm:allplanes} supplies a finite list of cones covering
the plane. Taking all their faces includes the lower-dimensional
strata, also at zero. The same conclusion holds for a rational
line or the zero space.

By \cite[Theorems~3.1 and~3.2]{EnE} the classes of $\mathcal S$
are rationally independent and every finite semibrick is stable
at one common integral weight. The equations $\theta(S)=0$
for $S\in\mathcal S$ therefore cut out a rational subspace of
dimension $n-|\mathcal S|\leq 2$. Indeed the pairing on the
projective and simple bases is diagonal with nonzero diagonal entries.
Applying the common-weight assertion to $\mathcal S\cup\{B\}$ puts
each such $B$ on the finite list for this subspace.
\end{proof}

\begin{corollary}\label{cor:locallyfinitebricks}
For an $E$-finite algebra of rank three each brick $B$ has only
finitely many isomorphism classes of bricks $D$ with
$\operatorname{Hom}_A(B,D)=\operatorname{Hom}_A(D,B)=0$.
Apart from finitely many bricks $D$, the supports of the top and
socle of $D$ form a partition of the three simples into two nonempty
parts.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:planestable} to $\{B\}$.
For the second assertion take the union of the three finite exceptional
sets obtained by taking $B$ simple, and exclude the simples themselves.
Any remaining brick has each simple as a quotient or a submodule.
A common simple quotient and submodule would produce a nonzero
noninvertible endomorphism.
\end{proof}

\subsection{Torsion classes and the missing directions}

Assume for the rest of this section that $n=3$ and $A$ is $E$-finite.
A torsion class is a full subcategory of $\operatorname{mod}A$
closed under isomorphisms, quotients, finite sums (including zero)
and extensions. For a torsion class $\mathcal T$ let
$\mathcal T^\perp=\{M:\Hom_A(T,M)=0\text{ for all }T\in\mathcal T\}$.
The pair $(\mathcal T,\mathcal F)$ with $\mathcal F=\mathcal T^\perp$
is a torsion pair. Every $M$ has a largest submodule in $\mathcal T$,
the sum of its $\mathcal T$-submodules. Its quotient belongs to
$\mathcal F$, by extension closure and the image factorization.
We call a full subcategory functorially finite if every module
admits a left and a right approximation by its objects. A right
approximation of $M$ is a map $T\to M$ from the subcategory through
which every such map factors, and a left approximation is dual.
For torsion classes functorial finiteness is equivalent to generation
by a single module under finite sums and quotients. In this case
$\mathcal F$ has a single cogenerator under finite sums and submodules
\cite{AIR,DIRRT}.
Write $\operatorname{tors}A$ for the lattice of torsion classes
ordered by inclusion. We give it the topology
of pointwise membership on isomorphism classes of modules.
Write $\mathcal T_\theta$ for the modules whose nonzero quotients
have strictly positive weight and $\overline{\mathcal T}_\theta$
for the analogous weak inequality. Both are torsion classes. Indeed
a quotient of an extension has a filtration by quotients of the
original two terms. Moreover $\mathcal T_\theta^\perp$ consists
exactly of modules all of whose submodules have nonpositive weight.
The image of any map from an object of $\mathcal T_\theta$ to
such a module vanishes. Conversely, in a module with a positive
submodule choose a submodule of maximum weight and, among those,
minimum length. Only finitely many dimension vectors occur. By
minimality every nonzero quotient of the chosen submodule is
positive, so this submodule witnesses failure of orthogonality.
In particular
\[
 \mathcal W_\theta=\overline{\mathcal T}_\theta
                      \cap\mathcal T_\theta^\perp .
\]
We call $\theta$ a weak separator
of a torsion pair $(\mathcal T,\mathcal F)$ if it is nonnegative
on $\mathcal T$ and nonpositive on $\mathcal F$. In particular every $\theta$ weakly separates $(\mathcal T_\theta,\mathcal T_\theta^\perp)$. A separator is strict if both inequalities are strict on nonzero objects.

\begin{theorem}\label{thm:missingcuts}
On the unit sphere in $K_{\mathbb R}$ the map
\[
 \theta\longmapsto\mathcal T_\theta
\]
is a homeomorphism from the complement of $\Sigma$ onto the
non-functorially-finite torsion classes. This complement is compact
and totally disconnected. Every point of it has three rationally
independent coordinates.
\end{theorem}

\begin{proof}
We first show that every torsion pair has a nonzero weak separator.
Consider the cone generated by the classes of nonzero modules in
$\mathcal T$ and the negatives of the classes of nonzero modules
in $\mathcal F$. Each finite family of these generators has convex hull avoiding zero. Otherwise there is a convex combination equal to zero with rational coefficients by rational linear feasibility, and clearing denominators gives nonzero
modules of equal class on the two sides, contrary to the Hom criterion
of \cite[Theorem~3.2]{EnE}. Every finite set of these inequalities
thus has a solution on the unit sphere, by strict separation of zero
from the convex hull of its generators. Compactness supplies the
claim, using nondegeneracy of the pairing to identify the dual space
with $K_{\mathbb R}$.

For a weak separator one has
$\mathcal T_\theta\subseteq\mathcal T
\subseteq\overline{\mathcal T}_\theta$.
The first inclusion follows by taking the torsion-free quotient of
a module in $\mathcal T_\theta$, and the second by quotient closure.
If $0\ne\theta\in\Sigma$, then $\mathcal T_\theta$ is functorially
finite and $\mathcal W_\theta$ is equivalent to a module category of
rank at most two \cite[Lemma~2.2 and Proposition~2.3]{EnE}.
The latter algebra is $E$-finite since an exact fully faithful
embedding preserves the equal-class Hom criterion. Hence
$\mathcal W_\theta$ has only finitely many bricks by
\cite[Theorem~8.4]{EnE}.
For $M\in\mathcal T$, the quotient by its $\mathcal T_\theta$-torsion
submodule belongs to $\mathcal T$ by quotient closure and to $\mathcal W_\theta$ by the intersection formula. Every object of this intersection is filtered by bricks in it.
Indeed a nonzero noninvertible endomorphism splits the induction on
length into its image and cokernel, both in the intersection by
quotient closure of $\mathcal T$ and wideness of $\mathcal W_\theta$.
Thus $\mathcal T$ is generated as a torsion class by
$\mathcal T_\theta$ and finitely many bricks. The torsion class generated by a finite set of modules is
compact in the torsion lattice. Indeed any directed join of torsion
classes is their union, so containing the finitely many generators
requires just one member of the directed system. Apply this to
a generator of $\mathcal T_\theta$ and the finite brick list.
By \cite[Theorem~3.2]{EnE} compact torsion classes are functorially
finite here.

If $\theta\notin\Sigma$, Theorem~\ref{thm:allplanes} gives rational
independence of its coordinates. Hence $\theta(M)\ne0$ for every
nonzero module, so the separator is strict and determines
$\mathcal T=\mathcal T_\theta$. This class cannot be functorially
finite. Otherwise $\mathcal T$ has a finite generator $G$ under
quotients of finite sums and $\mathcal F$ has a finite cogenerator
$H$ under submodules of finite sums, by the silting correspondence
and its dual. Strict signs on nonzero quotients of $G$ and nonzero
submodules of $H$ persist in a neighborhood of $\theta$ since only
finitely many classes occur. They imply strict signs on all nonzero
objects of $\mathcal T$ and $\mathcal F$, by filtering a quotient
of $G^m$ by quotients of $G$ and dually for $H^m$.
In this neighborhood rational weights are in $\Sigma$ and have
zero semistable category. They lie in interiors of maximal cones by
\cite[Lemma~2.2 and Proposition~2.3]{EnE}. All give the same torsion
class and hence the same maximal cone by the silting correspondence.
Closedness of that cone forces $\theta\in\Sigma$, a contradiction.

Every missing direction weakly separates its own torsion pair,
and every non-functorially-finite torsion class has at least one
unit weak separator, necessarily outside $\Sigma$.
Two distinct unit weak separators for a non-functorially-finite
class would be strict and could not be antipodal. Some integral
linear functional takes opposite signs on them, so a nonzero
positive combination belongs to a rational plane. It is again a
weak separator, contradicting the preceding paragraphs. This proves
bijectivity.

For the topology, the space of torsion classes is compact. The
conditions of containing zero and of closure under quotients, finite
sums and extensions are closed in the product of the two-point
membership spaces indexed by module classes.
To see that membership in the orthogonal class is also continuous,
note that for any fixed module $M$, membership in $\mathcal T^\perp$
means that $M$ has no nonzero submodule belonging to $\mathcal T$.
If it has one, take one of minimal length. This is a brick, since
the image of a nonzero noninvertible endomorphism would contradict
minimality. Only finitely many bricks of bounded length exist up to isomorphism by
\cite[Theorem~5.2]{EnE}. Thus this condition is a finite membership
test. Functorially finite classes are isolated by requiring
$G\in\mathcal T$ and $H\in\mathcal F$ as above.
The relation between unit weak separators and torsion pairs is
closed, being given by the weak inequalities one module at a time.
Restricted to the compact set of non-functorially-finite classes
it is therefore compact. Its two projections are continuous
bijections onto Hausdorff spaces by the uniqueness just proved,
so both are homeomorphisms. The space of torsion classes is totally
disconnected as a subspace of a product of discrete spaces.
\end{proof}

\begin{corollary}\label{cor:torsioninterval}
Let $\mathcal U\subseteq\mathcal V$ be functorially finite torsion
classes. If the classes of the modules in
$\mathcal H=\mathcal V\cap\mathcal U^\perp$ span a space of dimension
at most two, the interval $[\mathcal U,\mathcal V]$ is finite.
\end{corollary}

\begin{proof}
The interval is closed in the compact space of torsion classes.
If infinite, it has a nonisolated point $\mathcal T$, hence a
missing unit direction $\theta$ by Theorem~\ref{thm:missingcuts}.
Take a nonzero rational weight $\eta$ vanishing on $\mathcal H$.
For $|s|$ small the weights $\theta+s\eta$ are still strictly
positive on nonzero objects of $\mathcal U$ and strictly negative
on nonzero objects of $\mathcal V^\perp$, by the finite generator
and cogenerator argument in that theorem.
For $M\in\mathcal T$, the $\mathcal U$-torsion-free quotient
belongs to $\mathcal H\cap\mathcal T$. For $N\in\mathcal T^\perp$,
the $\mathcal V$-torsion submodule belongs to
$\mathcal H\cap\mathcal T^\perp$. Thus $\theta+s\eta$ still
separates $(\mathcal T,\mathcal T^\perp)$. Since $\theta$ is not
proportional to $\eta$, this contradicts uniqueness up to positive
scale.
\end{proof}

\begin{corollary}\label{cor:twosides}
Suppose $\theta\notin\Sigma$ and let $h\in K$ be strictly positive
on all simples. On each side of $t=0$ there are arbitrarily small
$|t|>0$ at which a brick $B_t$ is stable for $\theta+th$.
These bricks are distinct for distinct $t$, and
\[
 B_t\in\mathcal T_\theta\quad(t<0),\qquad
 B_t\in\mathcal T_\theta^\perp\quad(t>0),\qquad
 \operatorname{Hom}_A(B_s,B_t)=0\quad(s<t).
\]
For all sufficiently small such $|t|$, the top of $B_t$ contains
exactly the simples of positive $\theta$-weight in its support,
and its socle exactly the simples of negative $\theta$-weight.
\end{corollary}

\begin{proof}
The line $\theta+\mathbb Rh$ meets rational planes through zero
at a dense set of parameters. Indeed, for any $t_0$ choose a real
linear form $f$ vanishing at $\theta+t_0h$ with $f(h)\ne0$ and
approximate it by rational forms $f_i$. The parameters
$-f_i(\theta)/f_i(h)$ tend to $t_0$. By
Theorem~\ref{thm:allplanes} these intersections are in $\Sigma$.
In every open interval of parameters there is a point in the
interior of a maximal cone. To see this, a supported point in the
relative interior of a proper face has a nonzero semistable
category by \cite[Lemma~2.2 and Proposition~2.3]{EnE}.
The face cannot have dimension at most one, since then $\theta$
would lie in a rational plane spanned by that face and $h$.
It is therefore a facet, and the line meets it transversely
because $h$ is positive on its stable brick. A small move to the
side of a maximal cone containing this facet gives an interior point.

Each such maximal cone is closed and omits $\theta$. Moving from
its interior along the segment towards $\theta$, we reach a proper
face at some intermediate parameter $t$. A simple of the nonzero
semistable category there gives $B_t$. Necessarily
$t=-\theta(B_t)/h(B_t)$, so different parameters give different
bricks. Increasing the parameter strictly increases the weight
of each nonzero module. Semistability gives nonnegative weights
on quotients and nonpositive weights on submodules, proving the
two membership statements and, by considering the image of a map,
the Hom vanishing. Finally the signs on the simples are locally
constant at $\theta$, so the same inequalities together with
Corollary~\ref{cor:locallyfinitebricks} give the asserted supports.
\end{proof}

\section{A bounded test by reduction of the differential}\label{sec:test}
We prove Theorem~\ref{thm:test7}. Use an algebraic closure $L$ for all orbit assertions. The radical of $A\otimes_k L$ is $J\otimes_k L$, since this ideal is nilpotent and the quotient is $L^3$. Thus the vertices and the radical layers used below are preserved. A presilting representative over $k$ remains presilting there by the linear rank criterion below. In the reverse direction we will split actual differentials over $k$. Write $P_i$ for the indecomposable projectives. For left modules $P_i=Ae_i$, the maps from $P_i$ to $P_j$ identify with $e_iAe_j$ by the image of $e_i$. The condition on $J^3$ is imposed for both orders of every distinct pair.

\subsection{Orbits and the first layer}
For $g=\sum_i g_i[P_i]\in K$ put
$P^-=\bigoplus_i P_i^{\max(-g_i,0)}$ in degree $-1$ and
$P^+=\bigoplus_i P_i^{\max(g_i,0)}$ in degree $0$. A differential
between these terms is necessarily radical. Its number of projective
summands in both terms, with multiplicity, is $\|g\|_1$. Put
\[
 \mathcal M=\Hom_A(P^-,P^+),\qquad
 \mathcal G=\Aut_A(P^+)\times\Aut_A(P^-).
\]
The action is $(b,a)D=bDa^{-1}$. The stabilizer is open in the linear space of pairs with $bD=Da$, so orbit dimension is the rank of $(p,q)\mapsto pD-Dq$. The cokernel is the degree-one self-Hom in the homotopy category. Orbits are locally closed, so there is an open orbit exactly when the class belongs to the fan over the algebraic closure. Here we also use the fact that a minimal presilting differential has disjoint terms, as in Theorem~\ref{thm:rankthreecube}. Thus a ground-field differential in the geometric open orbit passes the rank test over the ground field. Conversely a finite fan coming from a brick-finite algebra covers the whole space \cite{DIJ,EnE}, so (1) implies (2), and (2) implies (3).

Assume (3). Modulo radical square the problem is the representation problem of a bipartite quiver $Q_1$ with one vertex per projective type in the two terms, and arrows for a basis of each radical space modulo its square from a negative to a positive type. If $m_i=|g_i|$, the action modulo the square factors through
$\prod_i\GL_{m_i}(k)$. Indeed radical changes act trivially there,
and scalar matrices on copies of each $P_i$ realize the entire
product, since the algebra is split. Every two-vertex test with multiplicities $(1,1)$ has an open orbit, and a surjective linear projection is open in the Zariski topology. An equivariant projection therefore carries such an orbit to an open orbit for the induced group. On a single pair of types the action on all parallel coefficients is by one ratio of scalars, so at most one coefficient is possible. Hence $Q_1$ has no parallel arrows. Its underlying graph is a subgraph of a three-vertex path.

An interval on a path has a copy of $k$ at each vertex of a
nonempty connected subpath, zero elsewhere and identity on every
arrow within that subpath. It is thin, meaning each dimension is
at most one. Its size is the sum of its dimensions.
By the generic representation we mean a representative $X$ in the
geometric open orbit of the prescribed dimension vector. It is a sum
\[
 X=\bigoplus_{a=1}^s X_a\otimes V_a
\]
of pairwise nonisomorphic thin indecomposables with multiplicity spaces $V_a$. Indeed the path has finite type and its indecomposables are intervals \cite{Gab}. For representations $R,T$ of $Q_1$ one has the exact sequence
\[
\begin{aligned}
0\to\Hom_{Q_1}(R,T)&\to\bigoplus_i\Hom_k(R_i,T_i)
 \xrightarrow{\delta}\bigoplus_{\alpha:i\to j}\Hom_k(R_i,T_j)\\
 &\longrightarrow\Ext^1_{Q_1}(R,T)\to0,\qquad
 \delta(f)_\alpha=f_jR_\alpha-T_\alpha f_i .
\end{aligned}
\]
Indeed an extension splits at every vertex, giving arbitrary
off-diagonal arrow entries, and changing vertex splittings adds the
displayed coboundary. The alternating dimension gives the Euler
pairing
$\langle x,y\rangle=\sum_i x_i y_i-\sum_{\alpha:i\to j}x_i y_j$
for $x=\dim R$, $y=\dim T$. For $R=T$ the same map $\delta$ is
the tangent map to the orbit with smooth stabilizer, so openness
is equivalent to zero self-$\Ext^1$. Hence the same list with arbitrary multiplicities, including zeros, still gives the open orbit for its dimension vector. There are at most three types. For instance, in the path with two edges ending at a common vertex order the intervals as the central simple, the two arms (intervals supported on a single edge), the full interval and the two outer simples. Nonzero maps between distinct types go forward in this order. Dualize for the reverse orientation, and use the same argument componentwise for fewer edges. On the selected types the Euler matrix thus restricts to a triangular matrix with diagonal ones, proving independence of their dimension vectors. Indeed a dependence would give a nonzero vector in the left kernel of this triangular matrix. The sum of the sizes of any two distinct types is at most five. The interval decompositions are defined over $k$ by the basis construction of Theorem~\ref{thm:rankthreecube}.

\subsection{The remaining matrix spaces}
Choose linear sections of the radical spaces modulo radical square, and lift $X$ entrywise to a matrix $D_0$. In the fibre all differentials are $D_0+Y$ with $Y$ in the square of the radical of the projective category between these terms. Radical changes of bases act by translations
\[
 Y\longmapsto Y+pD_0-D_0q
 \qquad(p\in\rad\End(P^+),\ q\in\rad\End(P^-)).
\]
All higher terms vanish since each of their entries is in an off-diagonal corner of $J^3$. The remaining group on the quotient is $\Aut_{Q_1}(X)$. Indeed bases on the multiplicity spaces lift as scalar matrices over each projective, and the stabilizer of $X$ lifted this way fixes $D_0$ exactly.

Write $D_a:P_a^-\to P_a^+$ for the lifted differential on one copy of $X_a$, using the same sections for all copies and all sublists. The quotient of the fibre is the vector space
\[
 \mathcal W=\bigoplus_{a,b}\Hom_k(V_a,V_b)\otimes W_{ba},\qquad
 W_{ba}=
 \frac{\rad^2(P_a^-,P_b^+)}
 {\rad(P_a^+,P_b^+)D_a+D_b\rad(P_a^-,P_b^-)}.
\]
This follows by taking blocks in the translation formula. Left and right multiplication by endomorphisms of $X$ descend separately since they intertwine the lifted differentials. The group acts by conjugation in this bimodule. Concretely a quiver map $h:X_a\to X_b$ lifts to a pair
$h^\pm$ of scalar block matrices satisfying
$h^+D_a=D_b h^-$. Thus postcomposition on an output block or
precomposition on an input block carries translations to
translations. This also identifies the group action on a class
$[Y]$ with $[g^+Y(g^-)^{-1}]$. The description commutes with
passing to a sublist. Whenever the original problem has an open orbit, it projects onto the open first-layer orbit, and its intersection with the fibre is an open orbit of the stabilizer. Projecting to $\mathcal W$ gives an open orbit there as well.
Conversely an open orbit in $\mathcal W$ over the open first layer
gives an open orbit in $\mathcal M$. Its inverse image in the fibre
is one stabilizer orbit since the translations fill the kernel.
The full orbit then has dimension the sum of the dimension of
the open first orbit and the dimension of the fibre, which equals
$\dim\mathcal M$. Local closedness of orbits gives the assertion.

Apply this observation with one copy of each type in any sublist of at most two types. These are among the tests by the bound five. For one type the scalar group acts trivially, so $W_{aa}=0$. For two types an elementary off-diagonal map acts trivially, since multiplication on either side could only contribute to a diagonal space. The effective diagonal torus has dimension at most one, whence
\[
 \dim W_{ba}+\dim W_{ab}\le1\qquad(a\ne b).
\]
Here the diagonal groups on the multiplicity spaces and the elementary maps $1+h$ for a single off-diagonal block $h$ generate the automorphism group. In the triangular order described above, ordinary block elimination removes each such entry using a quiver map. Compositions remain quiver maps, so the elimination stays in the group. For arbitrary multiplicities we may therefore treat $\mathcal W$ as a quiver with at most three vertices, without loops or parallel or opposite arrows, retaining also the elementary operations. Draw $a\to b$ if $\dim W_{ba}=1$. After fixing a basis in each such space, a class is specified by one matrix $V_a\to V_b$ per arrow.

\subsection{Cutting the triangle}
If the underlying graph is a forest, independent changes of bases already reduce every representation to intervals on at most three vertices. Otherwise the graph is a triangle. Suppose first the sum of sizes is at most five. With one copy at each vertex the torus has effective dimension at most two, whereas the space has dimension three. The open orbit forces some elementary operation to act nontrivially. The larger triples can be handled directly.

Indeed a larger triple must contain the full interval $\mathsf{F}$ and an arm $\mathsf{A}$. By dualizing we may take the center to be a sink. The remaining type cannot be the central simple $\mathsf{C}$ since the Euler pairing of $\mathsf{F}$ with $\mathsf{C}$ is $-1$. The natural inclusion $\mathsf{A}\to \mathsf{F}$ is the identity on the target projective. Precomposition induces a surjection $W_{\mathsf{F},\mathsf{F}}\to W_{\mathsf{F},\mathsf{A}}$ since it just restricts columns before taking quotients. Thus $W_{\mathsf{F},\mathsf{A}}=0$ and the triangle has an arrow from $\mathsf{F}$ to $\mathsf{A}$. There are two cases.
\begin{itemize}
\item With a second arm $\mathsf{B}$ there is likewise an arrow from $\mathsf{F}$ to $\mathsf{B}$. Suppose the remaining arrow is from $\mathsf{A}$ to $\mathsf{B}$, interchanging arms if needed. Restriction along $\mathsf{A}\to \mathsf{F}$ gives a surjection $W_{\mathsf{B},\mathsf{F}}\to W_{\mathsf{B},\mathsf{A}}$, hence a nonzero elementary operation with common target $\mathsf{B}$.
\item With an outer simple $\mathsf{S}$ there can be no arrow into $\mathsf{S}$ since its target projective is zero. Postcomposition along $\mathsf{A}\to \mathsf{F}$ induces a surjection $W_{\mathsf{A},\mathsf{S}}\to W_{\mathsf{F},\mathsf{S}}$ since the target projective is unchanged. Again an elementary operation acts nontrivially.
\end{itemize}
Thus in every triangle a nonzero elementary operation is available. The multiplication is defined over $k$, so nonvanishing after scalar extension suffices. For a map $h$ between distinct types the action of $1+h$ adds $hY-Yh$ since $h^2=0$ and $hYh$ factors through a zero diagonal block. Thus two arrows must share a source or share a target. In particular a cyclic orientation is impossible.

Transpose the matrices and reverse all arrows if the two arrows
share a target. Name the arrows $\alpha:U\to V$, $\gamma:U\to W$
and $\beta$ between $V$ and $W$ in either direction. Interchanging
$V,W$ if necessary, the elementary operation just obtained gives
\[
 \gamma\longmapsto\gamma+T\alpha,\qquad T:V\longrightarrow W
\]
for arbitrary $T$, with $\alpha,\beta$ fixed. Indeed the nonzero
multiplication between one-dimensional arrow spaces is a scalar
which can be absorbed into $T$. Postcomposition by the elementary
block from $V$ to $W$ acts only on arrows into $V$ and
precomposition only on arrows out of $W$. Apart from $\alpha$,
the only possible such arrow is a $\beta$ from $W$ to $V$, which
would contribute to zero diagonal blocks. Tensoring the elementary
quiver map with an arbitrary matrix on the multiplicities gives
the stated operation in all dimensions.

Set $U=U_0\oplus U_1$ with $U_0=\ker\alpha$. Define $T$ on
$\alpha(U_1)$ by $T\alpha u=-\gamma u$ for $u\in U_1$ and
extend linearly to $V$. After the operation $\gamma$ vanishes on
$U_1$. The three matrices now represent the path
\[
 U_1\ \text{---}\ V\ \text{---}\ W\ \text{---}\ U_0
\]
with independent changes of bases allowed at all four vertices.
Here is a direct interval decomposition over $k$. When
$\beta:V\to W$, take a basis of $W$ adapted to the flag
$\beta(\operatorname{im}\alpha)\subseteq\operatorname{im}\beta$
and the subspace $\operatorname{im}\gamma$. Such a basis results
by successively extending bases of intersections with this subspace
along the flag, then completing at each step. Lift the basis of
$\operatorname{im}\beta$ to $V$, choosing lifts of
$\beta(\operatorname{im}\alpha)$ in $\operatorname{im}\alpha$,
and adjoin a basis of $\ker\beta$ adapted to
$\ker\beta\cap\operatorname{im}\alpha$. The resulting basis of
$V$ is adapted to $\operatorname{im}\alpha$. Lift bases along
the two end arrows and add bases of their kernels. For the opposite
middle orientation interchange the ends. The three matrices in
these bases are partial permutation matrices. Their connected strings
of basis vectors give thin intervals. Undoing the split of the vertex, each interval uses at most four copies of first-layer types. In the triple of sizes $3,2,2$ the operation chosen above splits an arm of size two. In all other triangles the sum of sizes is at most six. Thus the total size per interval is at most nine, including the possible repeated vertex. This also bounds the forest case.

Finally choose representatives of the quotient matrices separately on these blocks. The difference from the original fibre element after the stated operations is a translation, so the differential itself splits as a direct sum on the same blocks. An indecomposable presilting differential projects to the open first-layer orbit, so its norm is at most nine. There are only finitely many such classes and at most one presilting isomorphism class per vector. The criteria of \cite{AIR,DIJ} prove (1), completing Theorem~\ref{thm:test7}.

\begin{corollary}
For a split $E$-finite algebra of rank three there are only finitely many bricks of Loewy length at most three, up to isomorphism.
\end{corollary}
\begin{proof}
The quotient by $J^3$ inherits $E$-finiteness by reduction of projective differentials. Apply Theorem~\ref{thm:rankthreecube} and inflate the bricks.
\end{proof}

\begin{corollary}\label{cor:geometric}
Under the algebra hypotheses of Theorem~\ref{thm:test7}, brick-finiteness is invariant under arbitrary field extension. One may use generic tangent ranks in the radius-five test even over a finite field.
\end{corollary}
\begin{proof}
It suffices that the indicated generic tangent ranks be full. This condition concerns nonvanishing of polynomials over the ground field and is invariant under field extension. Under this assumption the entire first-layer and fibre analysis above applies geometrically. For each multiplicity vector the open first layer has an interval representative over $k$. Over it the geometric fibre has only finitely many orbits, since the forest or the four-vertex path allows only finitely many interval sums of the specified sizes. Each orbit contains a point over $k$. Indeed the interval matrices can be taken with entries zero and one, the chosen elementary operation is defined over $k$, and the quotient blocks have linear sections over $k$. Thus the geometric open orbit meets the ground-field differentials, giving the required surjective tangent map over $k$. The projective basis is unchanged because the algebra is split.
\end{proof}

The \emph{endolength} of a brick is its dimension over its
endomorphism division ring, acting by evaluation. A \emph{generic
brick} is an $A$-module of infinite $k$-dimension with division
endomorphism ring and finite endolength. We allow arbitrary
modules only when speaking of generic bricks.

\begin{corollary}\label{cor:seven}
All seven implications in \cite[Section~1.1]{EnE} hold for the algebras of Theorem~\ref{thm:test7}. In particular, if there are infinitely many bricks, there are infinitely many pairwise nonisomorphic bricks stable at a common integral weight with one fixed endolength. Over an infinite field one can require a common dimension vector as well.
\end{corollary}
\begin{proof}
By \cite[Theorem~A]{EnE} each of the following implies $E$-finiteness. Every semibrick is finite, the simples form the only semibrick of size three, brick counts at each endolength are finite, there is no generic brick, stable brick counts at each fixed weight and endolength are finite, or all wide subcategories are functorially finite. Theorem~\ref{thm:test7} gives the common conclusion. For the family assertion use \cite[Proposition~2.8]{EnE}, passing to an infinite subfamily of one endolength if necessary since endolength is bounded by dimension.
\end{proof}

\subsection{Optimality of the testing radius}
\begin{example}\label{ex:sharp-radius}
Over any field consider the split basic algebra given by the following
category of indecomposable projectives, as in Example~\ref{ex:fourlayers}.
Take generators
\[
 P_1\xrightarrow{c}P_2\xrightarrow{b}P_3,\qquad
 a:P_1\to P_3,\quad l:P_2\to P_2,\quad t:P_3\to P_3 .
\]
The only nonzero quadratic products are
$r=ta=bc,\ x=tb,\ y=bl$, and $r,x,y$ are linearly independent.
Kill all cubics. Every class of norm at most four belongs to the
fan, whereas $(-2,-1,2)$ does not.
\end{example}
\begin{proof}
We verify the positive assertions by elementary reductions. In
each case the stated maximal ranks are achieved over the ground
field by coordinate matrices. To check surjectivity of the tangent
map we may extend scalars to the algebraic closure. An open orbit
there with such a representative gives the required rank over the
ground field.

For a single ordered pair of types only the arrows $a,b,c$ matter.
For $b$ put the coefficient $N$ at maximal rank. The coefficients
of $x,y$ may be changed independently by $HN,NS$ respectively.
If $N$ is onto there remains a map on its kernel to the target,
and if injective there remains a map from the domain to its
cokernel. In each case independent bases give an open orbit.
The arrow $a$ uses just the first operation and $c$ needs neither.
For $P_1^u\to P_2^v\oplus P_3^w$ with all multiplicities positive
and sum at most four, the stacked coefficients of $c,a$ are
generically injective. Choose both of maximal rank and images of
their duals in general relative position, a single open orbit
realized by coordinate matrices. The $r$ coefficient can be
eliminated by arbitrary left multiples of these two coefficients,
using $b,t$. Sign choices with an unused term type reduce to
the single-pair case.

It remains to consider $P_1^u\oplus P_2^v\to P_3^w$ with all
three multiplicities positive. Write $\mathsf{F}$ for the full first-layer
interval, $\mathsf{A},\mathsf{B}$ for the arms at $1,2$ and $\mathsf{S}_1,\mathsf{S}_2$ for the
outer simples. For triples $(1,1,1),(2,1,1),(1,2,1),(1,1,2)$
the open first layers are, respectively,
\[
 \mathsf{F},\quad \mathsf{F}\oplus \mathsf{S}_1,\quad \mathsf{F}\oplus \mathsf{S}_2,\quad \mathsf{A}\oplus \mathsf{B}.
\]
Direct substitution into the formula for $W$ gives zero diagonal
blocks. In the second case both off-diagonal blocks vanish, and
in the last two cases there is just one one-dimensional space,
from $\mathsf{S}_2$ to $\mathsf{F}$ or from $\mathsf{B}$ to $\mathsf{A}$ respectively.
Indeed left multiplication at the central vertex contributes
$(r,x)$ on $\mathsf{F}$, $r$ on $\mathsf{A}$ and $x$ on $\mathsf{B}$. Right multiplication
into the source of a target type containing the second arm
contributes $r$ on column one and $y$ on column two, when present.
There is no other contribution. Thus these fibres have an open
orbit (take any nonzero scalar when needed). Together with the
open first layer this gives an open orbit by the dimension formula.

For $(2,1,2)$ the first layer is $\mathsf{F}\oplus \mathsf{A}$. Now
$W_{\mathsf{A},\mathsf{F}}$ is the quotient of $kr\oplus(kx+ky)$ by $k(r,x)$,
of dimension two. Both diagonal spaces vanish. The two-type
argument excludes an open orbit, and hence excludes a presilting
representative over any field. This proves optimality of five.
\end{proof}

For an independent check \texttt{demonet\_gpu.py} tests tangent
ranks for all $70$ classes of norm at most five with nonzero
differential space in this example. In characteristics $2,3,5,7,11$
it samples $96$ matrices per class, replacing this sample by all
$2^{14}$ matrices over $\mathbb F_2$ at $(-2,-1,2)$ in
characteristic two. CPU and CUDA agreed on all $49888$ ranks.
The only class missing full rank in these tests was $(-2,-1,2)$,
with maximum $13$ instead of $14$. The proof above is independent
of the sample and covers every characteristic.

\subsection{Optimality of the bound on indecomposable classes}
\begin{example}\label{ex:nine}
There is a split basic brick-finite algebra with $J^3=0$ and an indecomposable two-term presilting class $(-2,-3,4)$.
\end{example}
\begin{proof}
Use projective generators $a:P_1\to P_3$, $b:P_2\to P_3$
and loops $l,m,t$ at $P_1,P_2,P_3$ respectively. The nonzero
quadratic products are
\[
                   r=ta,\qquad s=al,\qquad y=tb=bm ,
\]
with $r,s,y$ independent. Kill all cubics. We check the first
and second matrix problems of this section. The only nontrivial
sign pattern has differential from copies of $P_1,P_2$ to
copies of $P_3$, allowing absent vertices and ignoring isolated
terms. Use $\mathsf{F},\mathsf{A},\mathsf{B},\mathsf{S}_1,\mathsf{S}_2$ as in Example~\ref{ex:sharp-radius}
and let $\mathsf{C}$ be the central simple.

The compatible triples in the first layer are
\[
 (\mathsf{C},\mathsf{A},\mathsf{B}),\quad(\mathsf{F},\mathsf{A},\mathsf{B}),\quad(\mathsf{F},\mathsf{A},\mathsf{S}_1),\quad
 (\mathsf{F},\mathsf{B},\mathsf{S}_2),\quad(\mathsf{F},\mathsf{S}_1,\mathsf{S}_2).
\]
Indeed $\mathsf{C}$ is incompatible with $\mathsf{F},\mathsf{S}_1,\mathsf{S}_2$ and $\mathsf{S}_i$ with the
opposite arm, with all other pairs compatible by the Euler and
Hom calculations. Every compatible list is a sublist of a
displayed triple. On these triples the nonzero residual blocks
are one-dimensional, with arrows as follows.
\[
\begin{array}{c|l}
 \mathsf{C},\mathsf{A},\mathsf{B} & \mathsf{A}\to \mathsf{C},\ \mathsf{A}\to \mathsf{B}\\
 \mathsf{F},\mathsf{A},\mathsf{B} & \mathsf{F}\to \mathsf{A},\ \mathsf{F}\to \mathsf{B},\ \mathsf{A}\to \mathsf{B}\\
 \mathsf{F},\mathsf{A},\mathsf{S}_1 & \mathsf{S}_1\to \mathsf{A},\ \mathsf{S}_1\to \mathsf{F},\ \mathsf{F}\to \mathsf{A}\\
 \mathsf{F},\mathsf{B},\mathsf{S}_2 & \mathsf{F}\to \mathsf{B}\\
 \mathsf{F},\mathsf{S}_1,\mathsf{S}_2 & \mathsf{S}_1\to \mathsf{F}
\end{array}
\]
Indeed an input column at $1$ contributes $kr+ks$, one at $2$
contributes $ky$, if the output has a central term. Left
multiplication removes the line $(r,y)$ for $\mathsf{F}$, $r$ for $\mathsf{A}$
and $y$ for $\mathsf{B}$. Right multiplication removes $s$ in column one
when the output contains the first arm, and $y$ in column two
when it contains the second. There are no diagonal blocks.

Both triangles admit the elementary operation from the inclusion
$\mathsf{A}\to \mathsf{F}$ proved above. The forest and path reductions thus give
only finitely many orbits in the fibre for each multiplicity
vector over the geometric open first layer. Indeed a fixed total
dimension admits only finitely many interval sums, and each reduced
form can be taken over $k$ by using coordinate intervals and fixed
block lifts. The open first layer itself has a representative over
$k$. Thus a geometric open orbit exists with a representative
over $k$ for each dimension, proving $E$-finiteness and hence
brick-finiteness by Theorem~\ref{thm:test7}.

Take $\mathsf{F}\oplus \mathsf{A}\oplus \mathsf{B}^2$ as first layer. It is open by
compatibility. In the fibre take the scalar $\mathsf{F}\to \mathsf{A}$ nonzero
and the two vectors into the multiplicity space of $\mathsf{B}$ independent.
This is already an open orbit under the three diagonal groups,
and its lifts give presilting differentials. Explicitly one can take
\[
 P_1^2\oplus P_2^3\longrightarrow P_3^4,\qquad
 \begin{pmatrix}
 a&0&b&0&0\\
 r&a&0&0&0\\
 s&0&0&b&0\\
 0&s&0&0&b
 \end{pmatrix}.
\]
The two conditions persist under all changes preserving the first
layer. The only off-diagonal generators between the types come
from $\mathsf{A},\mathsf{B}\to \mathsf{F}$. The former adds a multiple of the first vector
into $\mathsf{B}$ to the second, while the latter acts trivially on the
quotient. In a direct sum decomposition we could identify the
summands of the first layer with coordinate copies by a first-layer
automorphism and take block diagonal lifts. The nonzero scalar
requires $\mathsf{F},\mathsf{A}$ to lie in the same summand. Both independent vectors
then force all copies of $\mathsf{B}$ into that summand. Minimality excludes
a contractible summand, and the differential is indecomposable with
the asserted class.
\end{proof}

The optional check \texttt{nine.py} eliminates the tangent equations
of this displayed differential using $48$ unit pivots over the
integers. In the kernel, the induced maps on both tops are
simultaneously triangular with one common diagonal scalar.
This checks both assertions independently of the interval argument.

\section{A sufficient condition in arbitrary Loewy length}\label{sec:cut}
The next argument is related to reduction by central radical elements
\cite{EJR}. We state it for a fixed sign choice, since the necessary
commutation can take place independently in different orthants.

\begin{proposition}\label{prop:signred}
Let $I\subseteq J$ be an ideal in a basic algebra of any rank.
Partition the projective indices into two sets $U,V$. Consider
all tuples of radical endomorphisms $z_i$ of $P_i$ satisfying
\[
 z_j f=f z_i\qquad
 (i\in U,\ j\in V,\ f\in\Hom_A(P_i,P_j)).
\]
Suppose that for each such pair $i,j$ the kernel of reduction
on $\Hom_A(P_i,P_j)$ modulo $I$ is contained in
$\sum_z z_j\Hom_A(P_i,P_j)$, summing over these tuples.
Then a differential with negative types in $U$ and positive types
in $V$ is presilting exactly when its reduction is. If the
hypothesis holds for every partition, reduction preserves and
reflects the set of presilting classes and the indecomposable
presilting classes.
\end{proposition}
\begin{proof}
Write $M=\Hom(P^-,P^+)$ and let $L$ denote the image of
$(p,q)\mapsto pD-Dq$. Use each tuple diagonally on copies, giving
$z^-,z^+$. Then $z^+L\subseteq L$ since $z^+D=Dz^-$. Surjectivity
after reduction gives
$M=L+\ker(M\to\bar M)$ by lifting endomorphisms of projectives.
The kernel is contained in $\sum_z z^+M$ by the block hypothesis.
Thus $M/L$ is the sum of the images of these radical operators.
All sufficiently long products vanish, so $M=L$. The converse
follows by projection. For all partitions this gives equality of
the sets of classes since every reduced differential lifts.
If a minimal presilting differential splits after reduction,
lift the two nonzero summands separately and take their sum.
This sum is presilting and isomorphic to the original by uniqueness
for a fixed class. Minimality ensures the reverse implication as
well.
\end{proof}

\begin{corollary}\label{cor:cuttest}
Theorem~\ref{thm:test7} continues to hold for split basic algebras
of rank three satisfying Proposition~\ref{prop:signred} with $I=J^3$
for every partition, without any restriction on Loewy length.
\end{corollary}
\begin{proof}
Apply the theorem to $A/J^3$ and use the presilting criterion for
brick-finiteness. The hypothesis is a finite linear algebra test
on the spaces of tuples and the spans of their images.
\end{proof}

For example, over $\mathbb Q$ take three projective types cyclically
indexed, loops $t_i$ with $t_i^m=0$ for $m\ge3$, and arrows
$a_i:P_i\to P_{i+1}$. Impose
\[
 t_{i+1}a_i=2a_it_i,\qquad a_{i+1}a_i=0.
\]
Every path with two crossing arrows vanishes. The spaces at a
vertex have basis $1,t_i,\ldots,t_i^{m-1}$ and the arrow spaces
have basis $a_it_i^s$, $0\le s<m$, by moving loops to the right
(or by using the corresponding twisted truncated polynomial
bimodules with zero pairwise products). Thus Loewy length is
$m+1$. A nontrivial partition sees just one oriented crossing
arrow, say $a_i$. Take $z_i=2t_i$, $z_{i+1}=t_{i+1}$ and zero
elsewhere. This proves the condition even for $I=J^2$. The latter
quotient has just a single matrix to reduce in each nontrivial
orthant and is brick-finite. In contrast a central radical element
would be a tuple of polynomials in the loops with zero constant
term. The coefficients of degree $s>0$ would be multiplied by
$2^{3s}$ around the cycle, so all are zero. This example distinguishes
the partition test from reduction using central radical elements
of the original algebra.

\subsection*{Provenance}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, literature searches, counterexample tests, programming and revision. The manuscript was drafted primarily with these tools. The author followed parts of the proofs. The optional computations in the supplement are independent checks of the examples.

\end{document}